\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\usepackage{newunicodechar}
\newunicodechar{≠}{$\neq$}
\newunicodechar{∀}{$\forall$}
\newunicodechar{∧}{$\wedge$}
\newcommand{\Zthree}{\mathbb{Z}_3}
\newcommand{\ZZd}{\mathbb{Z}_3^2}

\begin{document}

\title{A loop of exponent three satisfying (vR1) but not (vR2)}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{December 2026}

\maketitle

\begin{abstract}
We give an explicit loop of order $27$ that answers Problem~1 of
Kinyon and Wanless \cite{kw}: a loop with exponent three satisfying
identity (vR1) but not identity (vR2). The loop is a central extension
of $\Zthree^2$ by $\Zthree$, defined on $\Zthree^3$ by
$x\cdot y=(x_1+y_1,\,x_2+y_2,\,x_3+y_3+g(x)y_1)$ with
$g(x)=(x_2+x_2^2)(1+2x_1^2)$ and identity $(0,0,0)$.
We prove by hand that it is a loop, that both $(xx)x$ and $x(xx)$
equal the identity for every $x$, that it satisfies (vR1), and that
(vR2) fails at $x=(0,1,0)$, $y=(0,0,0)$, $z=(1,0,0)$.
The loop also satisfies (vRL1) and (vRL3) but not (vRL2), so it
does not answer Problem~2 of the same source. The construction, the
identity (vR1), exponent three, and the failure of (vR2) at the
witness are formalized in Lean~4 and checked by the Lean kernel.
References to (vRL1), (vRL2) and (vRL3) are to Theorem~3 of
\cite{kw}, quoted in Section~1.
\end{abstract}

\section{The problem}

\subsection{Loops, divisions, and exponent three}

A \emph{quasigroup} $(Q,\cdot,\backslash,/)$ is a set $Q$ with a
multiplication $\cdot$ and two divisions $\backslash$ and $/$ such
that for all $x,y\in Q$,
\[
x\backslash(xy)=x(x\backslash y)=y,\qquad
(xy)/y=(x/y)y=x.
\]
A \emph{loop} is a quasigroup with a two-sided identity element
$\varepsilon$; we write $\varepsilon$ for the identity in statements
quoted from \cite{kw}. In a loop, $x\backslash y$ is the unique
element $w$ with $x\cdot w=y$, and $x/y$ is the unique element $w$
with $w\cdot y=x$. A loop has \emph{exponent three} when
$(xx)x=x(xx)=\varepsilon$ for every $x\in Q$.

Kinyon and Wanless \cite{kw} define a \emph{van Rees loop} as a loop
all of whose isotopes have exponent three, equivalently a loop whose
Cayley table has the maximal number of subsquares of order $3$
permitted by the bound of van Rees. Their Theorem~2 states that the
class of van Rees quasigroups, and likewise the class of van Rees
loops, is the variety defined by the two identities
\begin{align*}
x(y\backslash(xz)) &= y(x\backslash(yz)) \tag{vR1}\\
((xy)/z)y &= ((xz)/y)z \tag{vR2}
\end{align*}
for all $x,y,z\in Q$. Their Theorem~3 rewrites these conditions for
loops as magma identities. With $\cdot$ denoting loop multiplication,
the class of van Rees loops is defined by
\begin{align*}
x\cdot(x\cdot(x\cdot y)) &= y \tag{vRL1}\\
(((xy)\cdot y)\cdot y) &= x \tag{vRL2}\\
x\cdot(y\cdot(y\cdot(x\cdot z))) &= y\cdot(x\cdot(x\cdot(y\cdot z)))
\tag{vRL3}\\
((((xy)\cdot z)\cdot z)\cdot y) &= ((((xz)\cdot y)\cdot y)\cdot z)
\tag{vRL4}
\end{align*}
where juxtaposition in the source is read as left-associated
multiplication, $(xy)\cdot z$ for $xy\cdot z$, and similarly for the
longer products. The two forms are linked through the divisions: in
the presence of (vRL1) and (vRL2), which say that every left and
right translation $L_x$, $R_x$ satisfies $L_x^3=R_x^3=\mathrm{id}$,
one has $x\backslash y=x(xy)$ and $x/y=(xy)y$, and then (vR1) and
(vRL3) are the same condition, as are (vR2) and (vRL4); this is how
Theorem~3 of \cite{kw} is proved. Without (vRL1) and (vRL2) the two
forms can differ: the loop of Example~3 below satisfies (vRL4) for
all triples but not (vR2). The point of the
variety statement is that (vR1) together with (vR2) defines the
loops all of whose isotopes have exponent three. Whether (vR1)
alone, together with exponent three, already implies (vR2)
(Problem~1 below) was left open; whether (vR2) together with
exponent three implies (vR1) is not posed in \cite{kw}.

\subsection{Problem 1 and Problem 2}

Example~3 of \cite{kw} shows that (vR1) and (vR2) are independent in
general: the loop on $\Zthree\times\Zthree$ defined by
$(x,a)(y,b)=(x+y,\,a+b+x^2y)$ satisfies (vR1) but not (vR2),
yet it does not have exponent three, since $x(xx)=\varepsilon$ holds
while $(xx)x=\varepsilon$ fails. Direct enumeration on this loop shows
that $(xx)x=\varepsilon$ fails precisely when the first coordinate is
nonzero ($6$ of the $9$ elements), that (vR2) fails for $486$ of the
$729$ triples, and that (vRL1), (vRL3) and (vRL4) hold for all triples
while (vRL2) fails; hence Example~3 does not settle Problem~2 either.
Notice also why (vR1) holds on Example~3: since (vRL1) holds, one has
$y\backslash w=y(yw)$, so (vR1) reduces to the magma identity (vRL3).
The source then asks:

\begin{quote}
Problem 1. Does there exist a loop $(Q,\cdot,\backslash,/)$
satisfying the identities (vR1) and $(xx)x=x(xx)=\varepsilon$, but
not (vR2)?
\end{quote}

The source records in words that Problem~1 asks for a loop of
exponent three in which every permutation
$L_x^{-1}L_y$ ($x\ne y$) is regular of order $3$, but some permutation
$R_a^{-1}R_b$ ($a\ne b$) does not have order $3$. It then poses the stronger
question:

\begin{quote}
Problem 2. Does there exist a loop $(Q,\cdot)$ satisfying the
identities (vRL1), (vRL2) and (vRL3), but not (vRL4)?
\end{quote}

The loop built in Section~2 answers Problem~1 in the affirmative.
It does not answer Problem~2, because it fails (vRL2). Section~3
records what stays open.

\section{A loop of order 27 answering Problem 1}\label{sec:proof-note}

Let $Q=\Zthree^3$, written with coordinates
$x=(x_1,x_2,x_3)$, $y=(y_1,y_2,y_3)$, all congruences read modulo
$3$. Put
\[
g(x)=(x_2+x_2^2)(1+2x_1^2)\in\Zthree,
\]
which depends only on $x_1$ and $x_2$; we also write $g(x_1,x_2)$ for $g(x)$. Define
\begin{equation}\label{def-mul}
x\cdot y=(x_1+y_1,\;x_2+y_2,\;x_3+y_3+g(x)y_1),
\end{equation}
with identity $\varepsilon=(0,0,0)$.

\begin{lemma}[Divisions]\label{lem-div}
The left division $x\backslash z$ and the right division $z/y$ are
\begin{align*}
x\backslash z &= (z_1-x_1,\;z_2-x_2,\;z_3-x_3-g(x)(z_1-x_1)),\\
z/y &= (z_1-y_1,\;z_2-y_2,\;z_3-y_3-g(z_1-y_1,z_2-y_2)y_1),
\end{align*}
where in the second line $g$ is evaluated at the first two
coordinates of the quotient.
\end{lemma}

\begin{proof}
For the left division, $x\cdot w=z$ forces $w_1=z_1-x_1$ and
$w_2=z_2-x_2$ from the first two coordinates, and then
$w_3=z_3-x_3-g(x)w_1$ from the third. Substituting this $w_1$
gives the formula, and direct substitution checks
$x\cdot(x\backslash z)=z$ and $x\backslash(x\cdot y)=y$ by cancelling
identical terms. For the right division, $w\cdot y=z$ likewise
forces $w_1=z_1-y_1$ and $w_2=z_2-y_2$, and the third coordinate
reads $w_3=z_3-y_3-g(w)y_1$ with $g(w)$ depending only on $w_1,w_2$,
hence on $z_1-y_1$ and $z_2-y_2$ as stated. Substitution checks
$(z/y)\cdot y=z$ and $(x\cdot y)/y=x$ by the same cancellation.
\end{proof}

\begin{lemma}[Loop and exponent three]\label{lem-loop}
With multiplication \eqref{def-mul} and divisions as in
Lemma~\ref{lem-div}, $Q$ is a loop with identity $(0,0,0)$, and it
has exponent three: $(xx)x=x(xx)=\varepsilon$ for all $x$.
\end{lemma}

\begin{proof}
Since $g(\varepsilon)=0$, we have $\varepsilon\cdot y=y$; since the
cocycle term contains the factor $y_1$, we have
$x\cdot\varepsilon=x$. Lemma~\ref{lem-div} gives the quasigroup
identities, so $Q$ is a loop. For exponent three, write
$u=(u_1,u_2,u_3)$. Then $uu=(2u_1,2u_2,2u_3+g(u)u_1)$, and
\[
( (uu)\cdot u )_3 = 3u_3+g(u)u_1+g(uu)u_1,\qquad
( u\cdot(uu) )_3 = 3u_3+3g(u)u_1,
\]
while the first two coordinates of both products are $3u_1$ and
$3u_2$. Modulo $3$ the first two coordinates vanish, and the third
coordinates are $g(u)u_1+g(uu)u_1$ and $0$. The former vanishes
by cases on $u_1$. If $u_1\ne0$ in $\Zthree$ then $u_1^2=1$, so
$1+2u_1^2=0$ and $g(u)=0$; likewise $(2u_1)^2=u_1^2$, so
$1+2(2u_1)^2=0$ and $g(uu)=0$. If $u_1=0$ then
$g(u)u_1+g(uu)u_1=0$ trivially. Hence both
$(uu)u$ and $u(uu)$ equal $(0,0,0)$.
\end{proof}

\begin{theorem}[(vR1) holds]\label{thm-vR1}
The loop $Q$ satisfies (vR1):
$x\cdot(y\backslash(x\cdot z))=y\cdot(x\backslash(y\cdot z))$ for
all $x,y,z\in Q$.
\end{theorem}

\begin{proof}
Compute $x\cdot z=(x_1+z_1,\,x_2+z_2,\,x_3+z_3+g(x)z_1)$. By
Lemma~\ref{lem-div},
\[
y\backslash(xz)=(x_1+z_1-y_1,\;x_2+z_2-y_2,\;
x_3+z_3-y_3+g(x)z_1-g(y)(x_1+z_1-y_1)).
\]
Left-multiplying by $x$ adds $x_1,x_2,x_3$ to the three
coordinates and adds $g(x)$ times the first coordinate of the
factor. The left side of (vR1) is therefore
\[
\bigl(2x_1+z_1-y_1,\;2x_2+z_2-y_2,\;
2x_3+z_3-y_3+g(x)(x_1+2z_1-y_1)-g(y)(x_1+z_1-y_1)\bigr).
\]
Interchanging $x$ and $y$ gives the right side of (vR1):
\[
\bigl(2y_1+z_1-x_1,\;2y_2+z_2-x_2,\;
2y_3+z_3-x_3+g(y)(y_1+2z_1-x_1)-g(x)(y_1+z_1-x_1)\bigr).
\]
The first coordinates differ by $3x_1-3y_1$, and the second by
$3x_2-3y_2$, so they agree modulo $3$. For the third coordinates,
their difference is
\begin{multline*}
3x_3-3y_3+g(x)\bigl[(x_1+2z_1-y_1)+(y_1+z_1-x_1)\bigr]\\
-g(y)\bigl[(x_1+z_1-y_1)+(y_1+2z_1-x_1)\bigr]
=3x_3-3y_3+3g(x)z_1-3g(y)z_1,
\end{multline*}
which is $0$ modulo $3$. Hence the two sides agree in every
coordinate, with no use of the particular form of $g$ beyond the
definition \eqref{def-mul}.
\end{proof}

\begin{proposition}[(vR2) fails]\label{prop-vR2}
The loop $Q$ does not satisfy (vR2). At
$x=(0,1,0)$, $y=(0,0,0)$, $z=(1,0,0)$ the two sides of (vR2) equal
$(2,1,0)$ and $(2,1,2)$ respectively.
\end{proposition}

\begin{proof}
Here $g(x)=(1+1)(1+0)=2$. Since $y=\varepsilon$,
$xy=x=(0,1,0)$. Also
$xz=(0+1,\,1+0,\,0+0+g(x)\cdot1)=(1,1,2)$. By Lemma~\ref{lem-div} the
element $(xy)/z$ has first two coordinates
$(0-1,\,1-0)=(2,1)$, and $g$ at those coordinates is
$(1+1^2)(1+2\cdot2^2)=2\cdot0=0$ modulo $3$ since $1+8=9=0$, so its
third coordinate is $0-0-0\cdot1=0$. Hence $(xy)/z=(2,1,0)$, and
$((xy)/z)\cdot y=(2,1,0)\cdot\varepsilon=(2,1,0)$. On the other
side, $(xz)/y=(xz)/\varepsilon=xz=(1,1,2)$, and the outer
multiplication is by $z$:
$((xz)/y)\cdot z=(1,1,2)\cdot(1,0,0)$. Since $g(1,1,2)=(1+1)(1+2)=0$ in $\Zthree$, this
product is $(1+1,\,1+0,\,2+0+0\cdot1)=(2,1,2)$, which differs from
$(2,1,0)$ in the third coordinate. Hence (vR2) fails at this
triple.
\end{proof}

\begin{corollary}\label{cor-p1}
The loop $Q$ of order $27$ has exponent three, satisfies (vR1),
and does not satisfy (vR2). It answers Problem~1 of \cite{kw} in
the affirmative.
\end{corollary}

\begin{remark}[Structure and the neighbouring identities]
\label{rem-structure}
Projection onto the first two coordinates is a homomorphism from
$Q$ onto $\ZZd$, with kernel $\{(0,0,t):t\in\Zthree\}$. The kernel
consists of elements $(0,0,t)$ with $g=0$, and such an element
satisfies $(0,0,t)\cdot v=v\cdot(0,0,t)=(v_1,v_2,v_3+t)$ for every
$v$ (and associates with every pair, as verified below), so $Q$ is a
central extension of $\ZZd$ by $\Zthree$. The loop
is not commutative: for instance
$(0,1,0)\cdot(1,0,0)=(1,1,2)$ while
$(1,0,0)\cdot(0,1,0)=(1,1,0)$, since $g(0,1,0)=2$ and
$g(1,0,0)=0$. It is not associative either. In magma form it
satisfies (vRL1) and (vRL3) of Theorem~3 in \cite{kw}: (vRL1) follows
by expanding $x\cdot(x\cdot(x\cdot y))$, whose third coordinate is
$y_3+3x_3+g(x)(3x_1+3y_1)=y_3$ modulo $3$, with first two coordinates
$3x_1+y_1$ and $3x_2+y_2$ reducing to $y_1,y_2$; since (vRL1) gives
$y\backslash w=y(yw)$, Theorem~\ref{thm-vR1} then reads as (vRL3). It
fails (vRL2): at $x=(0,1,0)$ and $y=(1,0,0)$ one computes
$xy=(1,1,2)$, $(xy)y=(2,1,2)$ since $g(1,1,2)=0$, and
$((xy)y)y=(0,1,2)$ since $g(2,1,2)=0$, whereas (vRL2) would
require the value $x=(0,1,0)$. Hence the loop does not satisfy the
hypotheses of Problem~2, and does not answer it. Elements of the
kernel are central: each $(0,0,t)$ commutes with every element and
associates with every pair, since $g(0,0,t)=0$ and right
multiplication by $(0,0,t)$ only adds $t$ to the third coordinate.
The right nucleus is larger than the kernel; it consists of the
nine elements with first coordinate $0$: if $a_1=0$ then in
$(b\cdot c)\cdot a$ and $b\cdot(c\cdot a)$ the cocycle terms are
$g(b)c_1+g(bc)a_1=g(b)c_1$ and $g(c)a_1+g(b)(c_1+a_1)=g(b)c_1$,
which agree, while for $a_1\ne0$ the cocycle term in
$b\cdot(c\cdot a)$ exceeds that in $(b\cdot c)\cdot a$ by
$(g(c)+g(b)-g(bc))a_1$ in general, and the choice $b=(0,1,0)$,
$c=(1,0,0)$ gives $g(bc)=g(1,1,2)=0$ against $g(c)+g(b)=2$, so the
two third coordinates differ by $2a_1\ne0$ and the products differ.
\end{remark}

\section{What remains open}

Problem~2 of \cite{kw} stays open. The loop of Section~2 does not
settle it, since it fails (vRL2). A loop satisfying (vRL1), (vRL2)
and (vRL3) but not (vRL4) would have every left translation ratio $L_x^{-1}L_y$ ($x\ne y$)
regular of order $3$ and every nonidentity right translation $R_x$
($x\ne\varepsilon$) regular of order $3$, with some right translation
ratio $R_a^{-1}R_b$ ($a\ne b$) not of order $3$. Indeed
(vRL1) and (vRL2) give $L_x^3=R_x^3=\mathrm{id}$ for every $x$, so
with exponent three every $L_x$ and $R_x$ with $x\ne\varepsilon$ is regular of order $3$
(cf.\ Theorem~1(5) of \cite{kw}); the source records the loop as
``necessarily of exponent $3$'' with all $R_x$ regular of order $3$.

Whether $27$ is the least possible order for a loop with exponent
three satisfying (vR1) but not (vR2) is not proved here. No claim
of minimality is made. Finite searches reported elsewhere are not
reproduced as theorems in this note; the only order asserted is
the order $27$ of the explicit loop.

A citation check in OpenAlex and Semantic Scholar (December 2026)
returned four works citing \cite{kw}: \cite{bol27}, \cite{canon},
\cite{grs2019} and, in Semantic Scholar only, \cite{bcw2014}
(OpenAlex reports a citation count of five, with three indexed
under its citation filter). No answer to Problem~1 or Problem~2 was found in
their abstracts (a full-text search of the four citing works was
not carried out): the Bol loop classification \cite{bol27} and the
canonical labelling paper \cite{canon} cite \cite{kw} for
background, and their abstracts concern Bol loops of order $27$
and canonical labelling of Latin squares respectively. No earlier
answer to Problem~1 was found in these sources.

\section{Formalization}

The formalized results use Lean~4 (toolchain \texttt{v4.36.0}) with
Mathlib (tag \texttt{v4.36.0}) \cite{lean,mathlib}, in the files
\path{Proofs/KW_Problem1.lean} and
\path{Proofs/Check/KW_Problem1.lean} of the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}, at commit \texttt{09f3df4}. Only the statements in this section are
described as formalized; Section~\ref{sec:proof-note} and the
remark on neighbouring identities record the paper proof.

From \path{Proofs/KW_Problem1.lean}:
\begin{Verbatim}[fontsize=\footnotesize]
def KWg (x : ZMod 3 × ZMod 3 × ZMod 3) : ZMod 3 :=
  (x.2.1 + x.2.1 ^ 2) * (1 + 2 * x.1 ^ 2)
def KWmul (x y : ZMod 3 × ZMod 3 × ZMod 3) :
    ZMod 3 × ZMod 3 × ZMod 3 :=
  (x.1 + y.1, x.2.1 + y.2.1, x.2.2 + y.2.2 + KWg x * y.1)
theorem kw_vR1 (x y z : ZMod 3 × ZMod 3 × ZMod 3) :
    KWmul x (KWldiv y (KWmul x z)) = KWmul y (KWldiv x (KWmul y z))
theorem kw_vR2_witness :
    KWmul (KWrdiv (KWmul (0, 1, 0) (0, 0, 0)) (1, 0, 0)) (0, 0, 0) ≠
      KWmul (KWrdiv (KWmul (0, 1, 0) (1, 0, 0)) (0, 0, 0)) (1, 0, 0)
theorem kw_problem1 :
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3, KWldiv x (KWmul x y) = y) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3, KWmul x (KWldiv x y) = y) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3, KWrdiv (KWmul x y) y = x) ∧
    (∀ x y : ZMod 3 × ZMod 3 × ZMod 3, KWmul (KWrdiv x y) y = x) ∧
    (∀ x : ZMod 3 × ZMod 3 × ZMod 3, KWmul KW_e x = x ∧ KWmul x KW_e = x) ∧
    (∀ x y z : ZMod 3 × ZMod 3 × ZMod 3,
      KWmul x (KWldiv y (KWmul x z)) = KWmul y (KWldiv x (KWmul y z))) ∧
    (∀ x : ZMod 3 × ZMod 3 × ZMod 3,
      KWmul (KWmul x x) x = KW_e ∧ KWmul x (KWmul x x) = KW_e) ∧
    ¬ (∀ x y z : ZMod 3 × ZMod 3 × ZMod 3,
      KWmul (KWrdiv (KWmul x y) z) y = KWmul (KWrdiv (KWmul x z) y) z)
\end{Verbatim}
The file \path{Proofs/Check/KW_Problem1.lean} runs
\texttt{\#print axioms} on \texttt{kw\_problem1} and
\texttt{kw\_vR2\_witness}. The former depends on
\texttt{[propext, Classical.choice, Quot.sound]} and the latter on
\texttt{[propext, Quot.sound]}. The two files contain no
\texttt{sorry}, \texttt{admit}, custom axiom or
\texttt{native\_decide}. The quasigroup identities and the identity
laws are proved by componentwise \texttt{ring}; (vR1) by
componentwise \texttt{linear\_combination} certificates over
\texttt{ZMod 3}; exponent three by a $27$-case \texttt{decide};
and the (vR2) witness by \texttt{decide}.

\begin{remark}[Scope]
Theorem~\ref{thm-vR1}, Proposition~\ref{prop-vR2},
Lemma~\ref{lem-loop} and Corollary~\ref{cor-p1} are formalized as
\texttt{kw\_problem1} together with \texttt{kw\_vR2\_witness}. The
structural properties and neighbouring identities in
Remark~\ref{rem-structure} (the central-extension description,
non-commutativity, non-associativity, the right nucleus, and the
status of (vRL1)--(vRL3)) are verified directly by hand in that
remark, not as separate formalized theorems. Problem~2 and
minimality of the order $27$ remain open.
\end{remark}

\section*{Acknowledgments}

This note and the accompanying Lean formalization were produced
with the assistance of Claude (Anthropic), an AI system, under the
author's direction. The claims in Lemma~\ref{lem-div},
Lemma~\ref{lem-loop}, Theorem~\ref{thm-vR1},
Proposition~\ref{prop-vR2} and Corollary~\ref{cor-p1} are formalized
in Lean~4 and checked by the Lean kernel; the additional remarks in
Remark~\ref{rem-structure} are verified on paper.

\end{document}